\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,60,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Mingzheng Lu},pdftitle={The modal logic of proper forcing},
  pdfsubject={Set theory and modal logic},pdfkeywords={proper forcing, S4, iterated Sacks forcing, stationary sets},
  bookmarksnumbered=true]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\Sfour}{\mathsf{S4}}
\newcommand{\Prop}{\mathrm{prop}}
\newcommand{\bx}{\Box_{\Prop}}
\newcommand{\dm}{\Diamond_{\Prop}}
\newcommand{\ML}{\mathsf{ML}^{\ZFC}_{\Prop}}
\newcommand{\PP}{\mathbb P}
\newcommand{\SSa}{\mathbb S}
\newcommand{\om}{\omega_1}
\newcommand{\ot}{\omega_2}
\newcommand{\s}{\vec s}
\newcommand{\tup}{\vec t}
\newcommand{\sq}{\mathcal S}
\newcommand{\len}{\operatorname{lh}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\col}{\operatorname{Col}}
\newcommand{\Card}{\operatorname{Card}}
\newcommand{\remn}{\operatorname{rem}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\bfseries The modal logic of proper forcing}
\author{Mingzheng Lu\\[3pt]\small School of Philosophy, Beijing Normal University}
\date{27 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that, if ZFC is consistent, the ZFC-provable propositional principles of proper forcing are exactly \(\Sfour\). The substitutions are parameter-free sentences of set theory. Every finite rooted preorder admits a labeling over \(L\) that works throughout all proper forcing extensions. We record successive choices by the least \(L\)-cardinals at which certain sets of countable subsets are stationary. The main preservation argument uses finite iterations of Sacks forcing. For a new tuple of iterated Sacks reals over \(L\), the countable sets of ordinals in the old universe that are constructible from the tuple are already constructible from its longest old initial segment. This protects earlier choices. A countably closed collapse followed by Sacks forcing realizes any desired next choice.
\end{abstract}

\section{Introduction}\label{sec:main}

A Suslin tree in \(L\) can acquire a cofinal branch in one proper forcing extension and a specializing function in another. The two outcomes are permanent and incompatible. To realize a finite tree of choices one needs more. After any intervening proper forcing, the choices already made must still be recognizable, and every continuation from the current node must remain possible.

For a sentence \(\theta\) of set theory put
\[
  \bx\theta\ \longleftrightarrow\
  \forall\PP\,\bigl(\PP\text{ is proper}\ \longrightarrow\
     \mathbf 1_{\PP}\Vdash_{\PP}\theta\bigr).
\]
We use nonempty set forcings, adjoining a largest condition when needed. The dual modality is \(\dm\). Each box quantifies over all forcing notions that are proper in the universe where that box is evaluated. Given a substitution \(\sigma\) by parameter-free sentences, let \(\varphi^\sigma_{\Prop}\) denote the resulting translation, commuting with the Boolean connectives. Write
\[
  \ML=\{\varphi:\text{ for every such }\sigma,\
                \ZFC\vdash\varphi^\sigma_{\Prop}\}.
\]

\begin{theorem}\label{thm:main}
For each \(\varphi\notin\Sfour\) there is a parameter-free substitution \(\sigma\) such that
\[
             \ZFC+V=L\ \vdash\ \neg\varphi^\sigma_{\Prop}.
\]
Consequently, if \(\ZFC\) is consistent, then \(\ML=\Sfour\).
\end{theorem}

This is a scheme for each fixed finite formula. In fact, we label every finite rooted preorder starting in \(L\) itself. The same local upper bound holds in certain extensions of \(L\) described in Corollary~\ref{cor:local}.

\paragraph{Previous work.}
Hamkins and L\"owe \cite{HL} computed the ZFC-provable logic of unrestricted forcing as \(\mathsf{S4.2}\). For proper forcing, Hamkins, Leibman and L\"owe \cite[Corollary~33(2)]{HLL} obtained the upper bound \(\mathsf{S4.3}\) over \(L\) and showed that \(\Diamond\Box p\to\Box\Diamond p\) fails there. We use their labeling method \cite[Definition~8 and Lemma~9]{HLL}. The ccc construction in \cite{Lu} also realizes finite trees by permanent choices. Its argument that a generic filter can meet uncountably many terms of a given \(\om\)-sequence of conditions relies on ccc. Even a countably closed forcing can have an antichain of length \(\om\).

\paragraph{The construction.}
Suppose that all reals are constructible in a proper forcing extension of \(L\). We can first make a sufficiently large successor cardinal \(\lambda\) of \(L\) into \(\ot\) without adding reals, and then add a Sacks real. By Gitik's theorem, the nonconstructible members of \([\lambda]^\omega\) now form a stationary set. On every smaller uncountable ordinal there was already a continuous covering chain of countable constructible sets, and its range remains club. Thus \(\lambda\) is recoverable as a minimum. Its index among the cardinals of \(L\) encodes the first choice.

To repeat the construction we test stationarity separately for every model \(L[\s]\) obtained by fewer than a prescribed finite number of Sacks steps. Further forcing may introduce new tuples \(\s\). Lemma~\ref{lem:prefix} shows how to use an old initial segment of each such tuple to preserve the minimum. Theorem~\ref{thm:permanent} proves permanence, and Lemma~\ref{lem:one} shows how to define exactly one more minimum. Section~\ref{sec:frames} turns the minima into modal labels. The appendices give proofs of the two results about Sacks forcing and stationary sets used in the argument.

\section{Countable sets and finite Sacks iterations}\label{sec:tools}

We write \(q\le p\) if \(q\) is stronger. For an uncountable set \(X\), let \([X]^\omega\) denote the set of countably infinite subsets of \(X\). A club there is cofinal under inclusion and closed under unions of increasing \(\omega\)-sequences. A set is stationary if it meets every club. Proper forcing preserves \(\om\) and every ground-model stationary subset of \([X]^\omega\) for every ground-model \(X\) as above \cite[Ch.~31]{Jech}. The formulation for cardinals gives the one for sets via any old bijection. The old set need not retain its cardinality.

\subsection{A background sentence preserved by proper forcing}

To make the argument with iterated modalities explicit, let \(\Psi\) be the conjunction of the following three first-order statements.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\om^L=\om\).
\item Every countable set of ordinals is contained in a set of ordinals belonging to \(L\) and countable in \(L\).
\item Every sufficiently large cardinal of \(L\) is a cardinal.
\end{enumerate}
We have
\begin{equation}\label{eq:invariant}
    \ZFC\vdash (V=L\ \longrightarrow\ \Psi)
    \qquad\text{and}\qquad
    \ZFC\vdash (\Psi\ \longrightarrow\ \bx\Psi).
\end{equation}
Indeed, \(L\) is unchanged by set forcing. In a proper forcing extension of \(W\), every countable set of ordinals is covered by a countable set in \(W\). For a sufficiently large ordinal \(\lambda\), the whole old set \(([\lambda]^\omega)^W\) remains stationary, hence cofinal, in the new \([\lambda]^\omega\). Apply (ii) in \(W\) to the covering set. Finally any set forcing preserves all ground-model cardinals above its size by the chain condition, giving (iii).

We call a universe satisfying \(\Psi\) a \emph{world}. In particular, \(L\) and all its proper forcing extensions are worlds. A proper forcing extension always uses a poset proper in the source world, and may be trivial. We use closure under two-step iteration \cite[Ch.~31]{Jech}.

\begin{lemma}[Coding countable sets]\label{lem:cover}
In a world \(W\), each countably infinite set \(a\) of ordinals has a real \(u\in W\) such that
\[
                         a\in N\quad\Longleftrightarrow\quad u\in N
\]
for every inner model \(N\) of \(W\) or of a further forcing extension.
\end{lemma}
\begin{proof}
By (ii) take a cover \(b\) of \(a\) with a bijection \(e:\omega\to b\) in \(L\). Use \(u=e^{-1}[a]\), identifying subsets of \(\omega\) with reals in \(2^\omega\). The same \(e\) belongs to all these models, and \(a=e[u]\).
\end{proof}

\begin{lemma}[Small domains]\label{lem:small}
Suppose \(|\lambda|=\aleph_1\) in \(W\), and \(C\subseteq[\lambda]^\omega\) is club there. There is a continuous strictly increasing sequence \(\langle a_\xi:\xi<\om\rangle\) in \(C\) whose range remains club in every \(\om\)-preserving extension.
\end{lemma}
\begin{proof}
In \(W\) enumerate \(\lambda\) in length \(\om\). At successor steps extend strictly in \(C\), including the next element of the enumeration, and at limits take unions. The union of the whole chain is \(\lambda\). In the extension any countable subset of \(\lambda\) is covered at a bounded stage by regularity of \(\om\). An increasing sequence of members of the chain with no last term has union the member at the supremum of its indices, even for a new sequence.
\end{proof}

\begin{theorem}[Gitik, specialized form]\label{thm:gitik}
Suppose \(N\) is an inner model of \(W\) with the same ordinals and the same \(\om\). If \(W\) has a real outside \(N\), then in \(W\)
\[
                    \{a\in[\ot^W]^\omega:a\notin N\}
                    \quad\text{is stationary}.
\]
\end{theorem}
This is the case \(\kappa=\om^W\), \(\lambda=\ot^W\) of \cite[Theorem~1.2]{DF}, due to Gitik \cite{Gitik}. The shared \(\om\) ensures that a set in \(N\) which is countable in \(W\) is countable in \(N\). There is no agreement requirement on \(\ot\). Appendix~\ref{app:gitik} gives a proof of the form used here.

\subsection{The reals of an iterated Sacks extension}

\begin{definition}\label{def:sacks}
Let \(\SSa\) be Sacks forcing, the nonempty perfect subtrees of \(2^{<\omega}\) ordered by inclusion. For \(j<\omega\), let \(\sq_j\) consist of tuples \(\s=\langle s_i:i<j\rangle\) of reals such that \(s_i\) is Sacks generic over \(L[\s\res i]\) for every \(i<j\). Put \(\sq_0=\{\varnothing\}\) and \(\sq_{<k}=\bigcup_{j<k}\sq_j\). We write \(L[\s]\) for \(L[r]\), where \(r\) codes the tuple by a fixed recursive convention. In particular \(L[\varnothing]=L\).
\end{definition}

At each step we take \emph{all} perfect trees of the current intermediate model. More precisely, for \(N=L[\s\res i]\) and \(x=s_i\), require that
\[
            G_x=\{T\in\SSa^N:x\in[T]\}
\]
be a filter meeting every dense subset of \(\SSa^N\) in \(N\). Here \(x\in[T]\) means that every finite initial segment of \(x\) belongs to \(T\), evaluated in the ambient universe. For each old perfect tree \(T\), the trees \(U\) with \(U\subseteq T\) or \([U]\cap[T]=\varnothing\) form a dense set, by restricting to a node outside \(T\) when necessary. Disjointness here is witnessed at a finite level by compactness. Thus an actual generic real recovers its filter by this test. Conversely, the dense sets requiring longer stems ensure that \(x\) is the real of \(G_x\). Consequently \(N[G_x]=L[\s\res i,x]\), and the iteration theorem for generic filters identifies the tuples with the generics for the successive Sacks steps over \(L\).

This is a first-order definition. For an old tuple all the models \(L[\s\res i]\), their dense sets and the filters given by the test are unchanged by further forcing. Membership of an old tuple in \(\sq_j\) is therefore absolute, although new tuples can enter \(\sq_j\).

\begin{lemma}[Finite Sacks degrees]\label{lem:degrees}
For \(\s\in\sq_j\), each real \(x\in L[\s]\) satisfies
\[
                     L[x]=L[\s\res i]\qquad\text{for some }i\le j.
\]
These \(j+1\) models have strictly increasing sets of reals. In particular the reals of \(L[\s]\) have exactly \(j+1\) constructibility degrees, where \(u,v\) have the same degree if \(L[u]=L[v]\).
\end{lemma}
\begin{proof}
This is the finite all-Sacks case of \cite[Proposition~7]{GH}, following work of Baumgartner and Laver \cite{BL} and Groszek \cite{G}. We give the argument. Take \(i\) least with \(x\in L[\s\res i]\). If \(i=0\) we are done. Otherwise, by Lemma~\ref{lem:reading} in Appendix~\ref{app:fusion}, a continuous function coded in \(L\) maps \(x\) to the real coding \(\s\res i\). Thus \(\s\res i\in L[x]\), giving equality. Each Sacks real is outside the preceding model, since the perfect trees omitting a given old real are dense. The codes of the initial segments realize all \(j+1\) degrees.
\end{proof}

\subsection{What a new tuple can contain from the old world}

\begin{lemma}[Longest old prefix]\label{lem:prefix}
Let \(U\) be a proper forcing extension of a world \(W\). For \(\tup\in\sq_j^U\) let \(\s\) be its longest initial segment in \(W\), possibly empty. Then \(\s\in\sq_{\len(\s)}^W\). For every ordinal \(\lambda\),
\begin{equation}\label{eq:trace}
       ([\lambda]^\omega)^W\cap L[\tup]
        =([\lambda]^\omega)^W\cap L[\s].
\end{equation}
\end{lemma}
\begin{proof}
The initial segment \(\s\) passes the genericity test in \(U\) and hence in \(W\). First let \(u\in W\cap L[\tup]\) be a real. By Lemma~\ref{lem:degrees} in \(U\) there is \(i\le j\) with \(L[u]=L[\tup\res i]\). Since \(u\) is old, \(L[u]\) is the same in both worlds. In particular
\[
                  \tup\res i\in L[u]\subseteq W.
\]
The maximality of \(\s\) gives \(i\le\len(\s)\), so \(u\in L[\s]\). This argument does not require \(W\) to be an intermediate model of the Sacks iteration.

Now let \(a\) belong to the left side of \eqref{eq:trace}. Take its real code \(u\) in \(W\) by Lemma~\ref{lem:cover}. Applying the coding equivalence first to \(L[\tup]\) and then to \(L[\s]\) gives
\[
             a\in L[\tup]\ \Longrightarrow\ u\in L[\tup]\
             \Longrightarrow\ u\in L[\s]\ \Longrightarrow\ a\in L[\s].
\]
The reverse inclusion follows from \(\s\) being an initial segment.
\end{proof}

\section{Permanent ordinals}\label{sec:permanent}
For \(k\ge1\) and \(\lambda>\om\), make the following definitions in the current world. We use \(\infty\) as a symbol for a missing minimum and order it above all candidate ordinals.
\begin{align}
 A_\lambda(\s)&=\{a\in[\lambda]^\omega:a\notin L[\s]\}, \nonumber\\
 B_k(\lambda)&\quad\longleftrightarrow\quad
    \forall\s\in\sq_{<k}\ \bigl(A_\lambda(\s)\text{ is stationary in }[\lambda]^\omega\bigr),\label{eq:test}\\
 \tau_k&=\min\{\lambda\in\Card^L:\om<\lambda\le\ot,\ B_k(\lambda)\}.
 \label{eq:tau}
\end{align}
The quantifier in \eqref{eq:test} requires stationarity separately for each tuple. Since \(\sq_{<k}\subseteq\sq_{<k+1}\), we have \(\tau_k\le\tau_{k+1}\). In particular, the indices with defined minima form an initial segment, possibly all positive integers. Different indices can give the same ordinal. The current \(\ot\) is always an \(L\)-cardinal, since any bijection in \(L\) would remain a bijection in the current world. We include smaller \(L\)-cardinals even when they have ceased to be cardinals in the current world. This allows the same ordinal to be tested again after a collapse.

All these tests are first-order. In particular, for fixed \(k\) one quantifies over finite tuples of reals and uses the definition of relativized constructibility, without quantifying over inner models.

\begin{proposition}[When a minimum is absent]\label{prop:absent}
For \(k\ge1\) in a world \(W\),
\begin{equation}\label{eq:absent}
 \tau_k=\infty\quad\Longleftrightarrow\quad
 \exists\s\in\sq_{<k}^W\ \bigl((2^\omega)^W\subseteq L[\s]\bigr).
\end{equation}
If exactly \(d<\omega\) of the minima are defined, then some \(\s\in\sq_d^W\) accounts for all the reals of \(W\). Conversely, if such a tuple of length \(d\) exists then exactly \(d\) minima are defined.
\end{proposition}
\begin{proof}
If the minimum is absent, \(B_k(\ot^W)\) fails. For the witnessing \(\s\), apply Theorem~\ref{thm:gitik} to \(L[\s]\subseteq W\), which have the same \(\om\) since \(L\subseteq L[\s]\subseteq W\). All reals of \(W\) must be in \(L[\s]\). Conversely, if all reals are there, Lemma~\ref{lem:cover} puts every countably infinite set of ordinals of \(W\) there, so \(A_\lambda(\s)\) is empty for all \(\lambda\).

If the first missing minimum is \(\tau_{d+1}\), the witness in \eqref{eq:absent} has length at most \(d\). A shorter tuple would already witness \(\tau_d=\infty\) when \(d>0\). Conversely, if a tuple of length \(d\) accounts for all the reals, the world has exactly \(d+1\) constructibility degrees of reals by Lemma~\ref{lem:degrees}. No shorter tuple in that world can account for all reals, by the same lemma. Apply \eqref{eq:absent} again.
\end{proof}

\begin{theorem}[Permanence]\label{thm:permanent}
If \(U\) is a proper forcing extension of a world \(W\) and \(\tau_k^W=\lambda<\infty\), then \(\tau_k^U=\lambda\). A proper forcing extension adding no reals leaves the entire sequence unchanged.
\end{theorem}
\begin{proof}
First we show that \(\lambda\) still passes the test. In \(U\) fix any \(\tup\in\sq_{<k}^U\). Take its longest old prefix \(\s\) from Lemma~\ref{lem:prefix}. The length is still less than \(k\), so in \(W\) the set \(A_\lambda^W(\s)\) was stationary. Properness preserves this very set as stationary in \(U\), even if \(\lambda\) is collapsed. By taking complements in the old domain in \eqref{eq:trace},
\[
        A_\lambda^W(\s)=([\lambda]^\omega)^W\cap A_\lambda^U(\tup).
\]
Thus \(A_\lambda^U(\tup)\) contains a stationary set. The old witness may depend on \(\tup\), which is exactly what \eqref{eq:test} allows. This proves \(B_k^U(\lambda)\).

For an \(L\)-cardinal \(\om<\mu<\lambda\), we have \(|\mu|^W=\aleph_1\), since \(\lambda\le\ot^W\). Failure of \(B_k^W(\mu)\) gives an old tuple \(\s\in\sq_{<k}^W\) and a club in \([\mu]^\omega\) all of whose members belong to \(L[\s]\). Lemma~\ref{lem:small} supplies a subclub that stays club in \(U\). Its members still belong to \(L[\s]\), and \(\s\) is still eligible. Thus \(B_k^U(\mu)\) fails. The \(L\)-cardinals are fixed. Since \(\om\) is preserved, every ordinal below \(\ot^W\) still has size at most \(\aleph_1\), whence \(\ot^U\ge\ot^W\). Thus \(\lambda\) remains in the search range and is still its least successful candidate.

If there are no new reals, a tuple witnessing the right side of \eqref{eq:absent} continues to do so. This also deals with every previously missing minimum.
\end{proof}

\section{Choosing the next ordinal}\label{sec:choice}
For an infinite \(L\)-cardinal \(\lambda=\aleph_\alpha^L\) write
\[
          \remn(\lambda)=j\quad\text{if }\alpha=\eta+j,\quad
           j<\omega,\quad \eta=0\text{ or }\eta\text{ a limit}.
\]
This finite remainder of the index is absolute for a fixed \(L\)-cardinal. Its value at the \emph{current} \(\ot\) can be changed repeatedly.

\begin{lemma}[Moving the second uncountable cardinal]\label{lem:collapse}
In every world \(W\), given \(m\ge1\), \(b<m\) and any ordinal bound, there is a countably closed forcing making \(\ot\) exceed that bound with \(\remn(\ot)\equiv b\pmod m\), leaving all \(\tau_k\) unchanged.
\end{lemma}
\begin{proof}
Choose a limit ordinal \(\eta\) so large that \(\aleph_\eta^L\) exceeds the bound, the current continuum, and the threshold in clause (iii) of \(\Psi\). Take an integer \(j\ge2\) with \(j\equiv b\pmod m\). Let
\[
   \nu=\aleph_{\eta+j-2}^L,\qquad
   \mu=\aleph_{\eta+j-1}^L,\qquad
   \lambda=\aleph_{\eta+j}^L .
\]
All three are cardinals in \(W\) by (iii), and \(\lambda=\mu^+\) there since every cardinal of \(W\) is an \(L\)-cardinal. In \(L\) we have \(\mu=2^\nu\) by GCH, so \((\mu^{\aleph_0})^L=\mu\). In particular there is in \(L\) a list of length \(\mu\) of all its countably infinite subsets of \(\mu\). By (ii) the range of any function \(\omega\to\mu\) in \(W\) is covered by a member of that list, intersecting a cover with \(\mu\) and enlarging it in \(L\) if necessary. Each member accommodates at most \(2^{\aleph_0}\) functions in \(W\). Hence in \(W\)
\[
             \mu\le\mu^{\aleph_0}\le\mu\cdot 2^{\aleph_0}=\mu .
\]

Use \(\col(\om,\mu)\) consisting of countable partial functions from \(\om\) to \(\mu\), ordered by extension. It is countably closed, hence proper and adds no reals. Its size is \(\mu\) by the calculation above, so it has the \(\lambda\)-chain condition and preserves \(\lambda\). The generic union maps \(\om\) onto \(\mu\), since any given argument can be put in the domain and any given value in the range. Each ordinal below \(\lambda\) had size at most \(\mu\), so the new \(\ot\) is precisely \(\lambda\). Apply Theorem~\ref{thm:permanent}.
\end{proof}

\newpage
\begin{lemma}[One more Sacks real]\label{lem:one}
Suppose exactly \(d<\omega\) minima are defined in a world \(W\). If \(x\) is Sacks generic over \(W\), then in \(U=W[x]\) exactly \(d+1\) minima are defined and
\begin{equation}\label{eq:step}
                  \tau_{d+1}^U=\ot^W=\ot^U .
\end{equation}
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:absent} take \(\s\in\sq_d^W\) such that \(N=L[\s]\) has exactly the reals of \(W\). We check the cardinal, the reals and the position of the new minimum in turn.

\emph{The cardinal.} Since \(N=L[r]\) for a real \(r\) coding \(\s\), \(N\) satisfies CH \cite[Ch.~13]{Jech}. As \(\om^N=\om^W\), its enumeration of the reals in length \(\om\) still works in \(W\). Thus CH follows here from the finite number of defined minima. Sacks forcing in \(W\) is proper \cite[Lemma~31.11 and Example~31.14]{Jech} and has size \(\aleph_1\), hence preserves both \(\om\) and \(\ot\).

\emph{The reals.} Perfect trees are coded by reals, so \(\SSa^N=\SSa^W\) as ordered sets. Every dense set from \(N\) is still dense in \(W\). Hence \(x\) is Sacks generic over \(N\) and \(\s^\frown\langle x\rangle\in\sq_{d+1}^U\). We claim that
\begin{equation}\label{eq:same}
                       (2^\omega)^U=(2^\omega)^{N[x]}.
\end{equation}
Indeed for any real \(y\in W[x]\), apply Lemma~\ref{lem:reading} with ground model \(W\), one step and input \(x\). There is a continuous function coded in \(W\) taking \(x\) to \(y\). Its real code belongs to \(N\). Evaluation uses only finite initial segments for each output bit, so \(y\in N[x]\). The name for \(y\) need not belong to \(N\). The other inclusion is immediate. Since \(N[x]=L[\s^\frown\langle x\rangle]\), Proposition~\ref{prop:absent} gives exactly \(d+1\) defined minima in \(U\).

\emph{The position.} Fix \(\om<\mu<\ot^W\). Every member of \(([\mu]^\omega)^W\) belongs to \(N\) by Lemma~\ref{lem:cover} and agreement on reals before the Sacks step. Lemma~\ref{lem:small} applied in \(W\) to the whole old domain gives a club in \(U\) all of whose members lie in \(N\). The old tuple \(\s\), of length \(d\), therefore witnesses failure of \(B_{d+1}^U(\mu)\). The new minimum exists and must equal \(\ot^W=\ot^U\).
\end{proof}

\begin{corollary}[Exact one-step choice]\label{cor:step}
From a world with exactly \(d<\omega\) defined minima, for any \(m\ge1\) and \(b<m\) there is a proper extension with exactly \(d+1\) defined minima and \(\remn(\tau_{d+1})\equiv b\pmod m\). The first \(d\) values are unchanged.
\end{corollary}
\begin{proof}
First use Lemma~\ref{lem:collapse}, then Lemma~\ref{lem:one}. The two-step iteration is proper. Theorem~\ref{thm:permanent} protects all earlier values.
\end{proof}

\section{From ordinals to modal countermodels}\label{sec:frames}
A labeling of a finite rooted preorder \((F,\le,w_0)\) over \(L\) assigns parameter-free sentences \(\ell_w\) to the points of \(F\). Exactly one must hold in each proper forcing extension of \(L\), with \(\ell_{w_0}\) true in \(L\). From a world labeled \(w\) the possible labels in further proper extensions must be exactly the \(v\) with \(w\le v\). We verify partition and accessibility under \(\Psi\).

\begin{proposition}\label{prop:tree}
Every finite rooted tree ordered by ancestry has a labeling.
\end{proposition}
\begin{proof}
Number the children of each nonleaf \(t\) by \(0,\ldots,m_t-1\). Start at the root. At depth \(d\) stop at a leaf or if \(\tau_{d+1}=\infty\). Otherwise take child number
\[
                     \remn(\tau_{d+1})\bmod m_t .
\]
The stopping node gives the label. The tree is finite, so the rule always stops. In \(L\) it stops at the root by Proposition~\ref{prop:absent} applied to the empty tuple.

Theorem~\ref{thm:permanent} preserves the path taken. At a nonleaf stopping point of depth \(d\), exactly \(d\) minima are defined. Corollary~\ref{cor:step} reaches any chosen child and stops there since \(\tau_{d+2}\) is missing. Repetition reaches every descendant, and trivial forcing retains the present label.
\end{proof}

\begin{example}
Consider the full binary tree with two successive choices. The parity of \(\remn(\tau_1)\) determines the first turn and that of \(\remn(\tau_2)\) the second. A single forcing can make both minima appear at once, even with the same value. For example, in \(L[c]\) for a Cohen real \(c\), its even and odd bits give mutually generic Cohen reals with incomparable constructibility degrees. By Lemma~\ref{lem:degrees} no finite Sacks tuple there accounts for all reals. All the \(\tau_k\) are therefore defined, and all equal \(\ot^L\), the only candidate since Cohen forcing preserves cardinals. This extension goes straight to a leaf.

If instead an extension stops after just one turn, its reals are precisely those of a one-step Sacks extension of \(L\) by Proposition~\ref{prop:absent}. Both second turns are then available, regardless of how the extension was reached.
\end{example}

\begin{theorem}\label{thm:labels}
Every finite rooted preorder has a labeling over \(L\) for proper forcing.
\end{theorem}
\begin{proof}
Quotient the preorder by mutual accessibility to obtain a finite partial order of clusters. Take the tree of all strictly increasing chains of clusters starting at the root cluster, ordered by end extension. The last-element map is monotone. From a chain ending at \(C\) any strictly larger cluster can be reached by appending that cluster. Proposition~\ref{prop:tree} therefore labels the quotient by taking disjunctions over chains with the same last element.

For each cluster \(C\) choose a surjection \(f_C:\{0,\ldots,m-1\}\to C\) where \(m\) is at least the largest cluster size. Choose \(f_{C_0}(2\bmod m)=w_0\) in the root cluster \(C_0\), since \(\remn(\ot^L)=2\). Refine the cluster label by selecting the point
\[
                    f_C\bigl(\remn(\ot)\bmod m\bigr).
\]
Lemma~\ref{lem:collapse} realizes each desired residue without changing the tree label, even at a leaf where all minima may be defined. Thus every accessible point can be reached by first reaching its cluster and then adjusting the residue. Inaccessible points are excluded by monotonicity on the quotient. The finite tables and indices can be written into the formulas as numerals. Neither a generic tuple nor an ordinal chosen during forcing is a parameter of a label.

In particular, for each fixed \(F\), \(\ZFC\) proves that under \(\Psi\) exactly one \(\ell_w\) holds and, for each \(w\in F\),
\begin{equation}\label{eq:back}
    \Psi\land\ell_w\ \longrightarrow\
    \left(\bx\bigvee_{w\le v}\ell_v\right)
       \land\bigwedge_{w\le v}\dm\ell_v .
\end{equation}
Each finite succession of choices gives a single proper forcing by two-step iteration. When the next poset is chosen in an extension, take a name for it by the maximum principle, restricting the preceding forcing to a cone if necessary. Such a restriction preserves properness. Finally \(\ZFC+V=L\) proves \(\ell_{w_0}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The finite model property for \(\Sfour\) \cite{CZ} gives a finite reflexive transitive countermodel for \(\varphi\notin\Sfour\). Restrict it to the points accessible from a refuting point \(w_0\). Apply Theorem~\ref{thm:labels} and replace each variable by the disjunction of the labels of the points where it holds, using a contradiction for the empty disjunction.

For the fixed countermodel \(M\), induction on subformulas \(\theta\) proves in \(\ZFC\) that
\[
  \Psi\ \longrightarrow\
  \left(\theta^\sigma_{\Prop}\ \longleftrightarrow\
         \bigvee_{\{w:\,M,w\models\theta\}}\ell_w\right).
\]
The Boolean steps use the partition. At a box, \eqref{eq:invariant} makes the induction hypothesis applicable in all proper forcing extensions. If all accessible points satisfy the inner formula, the box conjunct in \eqref{eq:back} suffices. Otherwise the diamond for a refuting accessible point yields failure of the box. This is the labeling argument of \cite[Lemma~9]{HLL} with the background sentence displayed explicitly.

Since \(V=L\) implies \(\Psi\) and the root label, we obtain \(\ZFC+V=L\vdash\neg\varphi^\sigma_{\Prop}\). The induction uses the forcing theorem one formula at a time and requires no transitive set model. By the constructibility theorem, consistency of \(\ZFC\) suffices to rule out a \(\ZFC\)-proof of the instance. 

For the lower bound, the forcing theorem gives distribution of the box over implication and necessitation for \(\ZFC\)-theorems. Trivial forcing gives reflexivity. For transitivity, if \(\bx\bx\theta\) fails, some condition in a proper forcing forces the existence of a proper poset with a condition forcing \(\neg\theta\). Restrict the first forcing to that condition and take names for the second poset and its witnessing condition. The two-step iteration is proper, so \(\bx\theta\) fails. This proves the axiom \(\mathsf{4}\). Substituting modal formulas amounts to substituting their set-theoretic translations, so \(\Sfour\subseteq\ML\).
\end{proof}

\begin{corollary}\label{cor:local}
Fix a standard natural number \(d\). Let \(W\) be a proper forcing extension of \(L\) whose reals are exactly those of \(L[\s]\) for some \(\s\in\sq_d^W\). The modal formulas true in \(W\) under every parameter-free substitution for proper forcing are exactly those in \(\Sfour\).
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:absent} exactly \(d\) minima are defined in \(W\), and these persist by Theorem~\ref{thm:permanent}. Read the sequence starting at \(\tau_{d+1}\) and send the current remainder modulo \(m\) in the root cluster to its designated point. If the modified procedure stops at a nonleaf of depth \(e\), exactly \(d+e\) minima are defined, so Corollary~\ref{cor:step} applies. Only the finite offset and a finite residue enter the formulas. The preceding argument applies starting at \(W\).
\end{proof}

\appendix
\section{Reading a real in a finite Sacks iteration}\label{app:fusion}

The following is the finite case of the first assertion of Hart and van der Steeg \cite[Theorem~11]{HS}. See also Geschke and Quickert \cite[Lemma~74(a)]{GQ}. We give a direct proof using refinements that preserve specified splitting levels. Both the ground model and the output real are arbitrary.

\begin{lemma}\label{lem:reading}
Over a ground model \(V\), let \(\PP_m\) be the iteration of \(m\) Sacks forcings, \(0<m<\omega\), using all perfect trees of the intermediate universe at each step. Write \(V_i\) for the extension through the first \(i\) steps. If \(x,y\in(2^\omega)^{V_m}\) and \(x\notin V_{m-1}\), there is a continuous function \(f:2^\omega\to2^\omega\) with a code in \(V\) such that \(f(x)=y\). The code is evaluated in \(V_m\).
\end{lemma}
\begin{proof}
Write \(V_m=V[G]\) and take names \(\dot x,\dot y\) for the given reals. Let \(\dot R_{m-1}\) be the lifted \(\PP_{m-1}\)-name for the set of reals at stage \(m-1\). By the truth lemma choose \(p\in G\) such that
\[
             p\Vdash_{\PP_m} \dot x,\dot y\in 2^\omega
                   \ \land\ \dot x\notin\dot R_{m-1}.
\]
We show that conditions forcing a reading by a ground-model code are dense below \(p\).

\emph{Splitting levels.} For a perfect tree \(T\) and \(u\in 2^n\), follow the first \(n\) splits according to \(u\), taking the indicated immediate successor at each split. Write \(T[u]\) for the cone just after the last of these choices, including all predecessors. For \(n=0\) take \(T[u]=T\). For \(a\in\PP_m\) and \(\sigma\in(2^n)^m\), write \(a*\sigma\) for the condition restricting \(a(i)\) to \(a(i)[\sigma_i]\) at each coordinate \(i\). This is an operation on names, performed on the actual tree in \(V_i\). These conditions form a finite maximal antichain below \(a\). Indeed, distinct choices are incompatible at their first disagreement. To refine an arbitrary condition below \(a\) into some \(a*\sigma\), proceed in order. At each coordinate strengthen the earlier part to choose a cone compatible with the current tree, and take a name for a common refinement there.

Write \(b\le_n a\) if \(b\le a\) and at each \(i\), \(b\res i\) forces that \(b(i)\) and \(a(i)\) have the same splitting nodes indexed by strings of length less than \(n\). Then \(b*\sigma\le a*\sigma\). If \(p_{n+1}\le_n p_n\) for \(n\ge1\), there is a lower bound \(q\) with \(q\le_n p_{n+1}\) for every \(n\). Indeed, having constructed \(q\res i\) below all the corresponding initial segments, take at \(i\) a name for the intersection of the decreasing trees. Every node of the intersection has a splitting extension there. Choose a preserved splitting level higher than the length of the node and use the fact that the splitting nodes on this level meet every branch of the tree at that stage. This proves the fusion assertion by induction on \(i\).

\emph{Amalgamation.} Given \(r\le a*\sigma\), we can find \(b\le_n a\) with \(b*\sigma\le r\). We can also impose \(b*\tau\le s\) for \(s\le a*\tau\) if \(\sigma\ne\tau\) and \(r\res i=s\res i\), where \(i\) is the first coordinate of disagreement.

To see this, construct \(b\) in order of coordinates. At coordinate \(h\), split into cases according to the earlier choices in the finite antichain for \(b\res h\). On the case matching \(\sigma\res h\), replace the cone \(a(h)[\sigma_h]\) by \(r(h)\), keeping every other cone. The earlier condition on this case already strengthens \(r\res h\), so the replacement is a perfect subtree of the required cone. For the second requirement make the corresponding replacement for \(\tau\). Before \(i\) the prescriptions coincide, at \(i\) they replace disjoint cones apart from common predecessors, and after \(i\) they apply on disjoint cases. Use the union of the resulting cones, which preserves the first \(n\) splits, and mix the names along the earlier antichain. This proves both assertions.

\emph{Separating two choices.} Fix \(a\le p\) and distinct \(\sigma,\tau\in(2^n)^m\). The conditions \(a*\sigma\) and \(a*\tau\) have a common initial part through the coordinates below their first disagreement \(i\). In a \(\PP_i\)-extension containing this initial part, each remaining tail forces \(\dot x\) to be outside \(V_i\), since \(i\le m-1\). The first tail cannot decide every bit of \(\dot x\), for then the forcing relation in \(V_i\) would give a real of \(V_i\) forced equal to \(\dot x\). Choose an undecided bit, strengthen the second tail to decide it, and strengthen the first to decide it oppositely. By the forcing theorem we may strengthen the common initial part so that the bit index and the two values are fixed, and take names for the two stronger tails. The resulting conditions have identical initial parts below \(i\). Two-choice amalgamation now yields \(b\le_n a\) whose two restrictions force conflicting values at that bit.

\emph{Reading the output.} Start with any \(p_1\le p\). At step \(n\ge1\), starting with \(p_n\), handle all pairs of distinct choices in \((2^n)^m\) successively as above. Then use single-choice amalgamation to decide \(\dot y(n-1)\) on each choice. All these refinements preserve the first \(n\) splits, hence all decisions previously made on the corresponding restrictions. Call the result \(p_{n+1}\).

For each \(\sigma\) the finitely many bit decisions for \(\dot x\) recorded on its restriction define a clopen set \(K_\sigma\) at this step. The sets are pairwise disjoint by separation. Define the \((n-1)\)-st output bit on \(K_\sigma\) to be the value decided for \(\dot y(n-1)\) there, and zero off their union. The sequence of finite tables is a real code in \(V\) for a total continuous function \(f\). In particular it can be interpreted on new inputs without treating a ground-model graph as a function on new reals. The fusion \(q\) forces the desired equality bit by bit, since its restrictions at each step form a maximal antichain below it and refine the restrictions of \(p_{n+1}\). Since \(p_1\le p\) was arbitrary, \(G\) meets this dense set below \(p\).
\end{proof}

\section{The club argument behind Gitik's theorem}\label{app:gitik}
We include the argument to make explicit why agreement on \(\ot\) is unnecessary. We prove the three-set coding assertion of Gitik, as described in \cite[p.~18]{Moore}. In the outer world fix \(\kappa=\ot\), a club \(E\subseteq[\kappa]^\omega\), and \(r\in 2^\omega\). We will find \(A,B,C\in E\) such that \(r\in L[A,B,C]\).

For each finite \(s\subseteq\kappa\), choose \(F(s)\in E\) containing \(s\) and all the elements of \(F(t)\) for \(t\subsetneq s\), by induction on size. Put \(H(Z)\) equal to the least superset of \(Z\) closed under this operation, meaning \(F(s)\subseteq H(Z)\) for every finite \(s\subseteq H(Z)\). It is obtained by iterating the operation of adjoining all such values for \(\omega\) stages. For countable \(Z\) the hull is countable and lies in \(E\), by taking the increasing union of the \(F\)-values on finite initial segments of an enumeration of the hull.

In a game of length \(\omega\), player I plays a club \(D_i\subseteq\kappa\) at round \(i\). Player II responds with \(\gamma_i\in D_i\) of cofinality \(\om\) and \(\beta_i<\gamma_i\). Player II wins if
\[
          H(\{\gamma_i:i<\omega\})\cap[\beta_j,\gamma_j)=\varnothing
                                      \qquad(j<\omega).
\]
Any failure is witnessed by finitely many moves, by finitarity of the closure. Thus the game is open for I and determined in ZFC. Indeed, starting from the positions witnessing failure, iteratively mark a position of I if some successor is marked, and a position of II if all successors are marked, taking unions at limits. This stabilizes since the positions form a set. On the marked region I can force a witness by decreasing the marking rank, and elsewhere II can stay outside the region.

Suppose I has a winning strategy. For a finite sequence \(h\) of replies by II let \(D(h)\) be the next club prescribed by this strategy, taking \(D(h)=\kappa\) for illegal histories. There is a club of limit ordinals \(\delta<\kappa\) closed under the functions
\[
                (h,\xi)\longmapsto \min\bigl(D(h)\setminus(\xi+1)\bigr),
\]
one finitary function on ordinals for each length of \(h\). Indeed, starting above any bound, close under these functions in countably many stages, using regularity of \(\kappa\) to stay below it. Closure is also preserved at limits of closure points. Thus if all entries of \(h\) are below such a \(\delta\), then \(D(h)\cap\delta\) is cofinal in \(\delta\), so \(\delta\in D(h)\).

Choose strictly increasing \(\delta_i\) of cofinality \(\om\) in this club for \(i<\omega\). Set \(\gamma_i=\delta_i\) and \(H_*=H(\{\delta_i:i<\omega\})\). Choose \(\beta_i<\delta_i\) strictly above \(\sup(H_*\cap\delta_i)\), possible since \(H_*\) is countable. These replies give a legal play against the strategy, since all earlier endpoints are below \(\delta_i\) at round \(i\). They win for II, a contradiction.

Fix a winning strategy for II. After any compatible finite history the possible next \(\gamma\)'s form a stationary set, since I can play any club. Choose one response for each possible \(\gamma\). By pressing down, a single value of \(\beta\) works for unboundedly many \(\gamma\)'s. Keep such a value available at each history.

Run three copies of the strategy, with successive upper endpoints denoted by \(a_i,b_i,c_i\). At round \(i\) choose \(a_i\) above all preceding endpoints and the current fixed lower endpoints in the three plays. Inspect the next fixed lower endpoint in the first play. Choose \(b_i,c_i\) above both it and \(a_i\), with
\[
                          b_i<c_i\quad\Longleftrightarrow\quad r(i)=1,
\]
taking distinct endpoints. This is possible by unboundedness in each play, choosing the appropriate club move for I each time. Let \(A,B,C\) be the hulls of the respective upper endpoints. The lower endpoints in the second and third plays at round \(i\) are below \(a_i\), and the next lower endpoint in the first play is below both \(b_i\) and \(c_i\). Both are below \(a_{i+1}\). The omitted intervals therefore give
\[
\begin{gathered}
  b_i=\min(B\setminus a_i), \qquad c_i=\min(C\setminus a_i),\\
  a_{i+1}=\min(A\setminus b_i)=\min(A\setminus c_i).
\end{gathered}
\]
Thus \(A,B,C\) and the ordinal \(a_0\) recover \(r\) by recursion. If \(E\) consisted of members of the inner model \(N\) of Theorem~\ref{thm:gitik}, the three sets and \(a_0\) would belong to \(N\). The recursion would put every outer real in \(N\), even though \(E\) itself need not belong to \(N\). This proves the theorem.

\section*{Proof checking and AI assistance}
The author selected the problem and used OpenAI's ChatGPT and Codex to find and develop the proof and to draft and revise the manuscript. Three AI agents independently reviewed the arguments. The proofs are given in ordinary mathematical language and have not been formalized in a proof assistant.

\end{document}